\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathpazo,microtype}
\usepackage[letterpaper,hmargin=1.07in,top=1.04in,bottom=1.01in,headheight=12pt,headsep=16pt]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{174862}
\usepackage[unicode,colorlinks=true,allcolors=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={The rainbow Tur\'an threshold for cliques and a sharp edge deficit},
  pdfauthor={Matthew Teschke},
  pdfsubject={Combinatorics and extremal graph theory},
  pdfkeywords={rainbow Tur\'an numbers, proper edge colorings, cliques, extremal graph theory, independent transversals}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\bb}{\binom}
\newcommand{\lo}[1]{\lfloor #1\rfloor}
\newcommand{\up}[1]{\lceil #1\rceil}

\title[The rainbow Tur\'an threshold for cliques]{The rainbow Tur\'an threshold for cliques\\and a sharp edge deficit}
\author{Matthew Teschke}
\date{24 December 2026}
\begin{document}

\begin{abstract}
For properly edge-colored graphs with no rainbow $K_k$, we show that the threshold for the balanced Tur\'an graph to be the unique underlying extremizer is $\Theta(k^3/\log k)$. Above a sufficiently large constant times this scale, requiring a $K_k$ costs exactly $\lfloor n/r\rfloor+\lfloor(n+1)/r\rfloor-9$ edges, where $r=k-1$. We classify the resulting extremizers and prove that each contains the same colored $K_{1,3,3,3}$ up to relabeling. The proof reduces to a sharp pair-covering bound for forbidden triples and quadruples. Our transversals avoid these sets, have exactly uniform marginals and preserve joint probabilities of bounded compatible choices to relative error $o(1)$.
\end{abstract}
\maketitle

\section{Two questions about rainbow cliques}
A proper edge coloring distinguishes incident edges. A rainbow clique has all edge colors distinct. Write $\ex^*(n,K_k)$ for the maximum number of edges in a properly colored simple graph on $n$ vertices with no rainbow $K_k$, and $f(n,k)$ for the maximum if we also require a $K_k$.

Put $r=k-1$ and let $t_r(n)$ count the edges of the balanced complete $r$-partite graph $T_r(n)$. For fixed $k$ and sufficiently large $n$, Keevash, Mubayi, Sudakov and Verstra\"ete \cite[Proposition 1.1]{KMSV} proved $\ex^*(n,K_k)=t_r(n)$. Uniqueness follows from \"Ozkahya and Person \cite[Theorem 2]{OP}, since in the absence of a rainbow $K_k$ every part of their decomposition is a single edge. How large must $n$ be as $k$ grows? What does it cost to retain one $K_k$?

\begin{theorem}\label{thm:main}
For $k\ge4$, let $R(k)$ be the least $N$ such that for all $n\ge N$ we have $\ex^*(n,K_k)=t_r(n)$ with $T_r(n)$ the unique underlying extremal graph up to isomorphism. Then
\[
 R(k)=\Theta(k^3/\log k).
\]
There is an absolute $C$ such that for $n\ge Ck^3/\log k$ the equality and uniqueness above hold and
\begin{equation}\label{eq:rain}
 f(n,k)=t_r(n)-\lo{n/r}-\lo{(n+1)/r}+9 .
\end{equation}
In this range all graphs attaining $f(n,k)$ arise from $T_r(n+2)$ by deleting one vertex from each of three distinct parts and adding a vertex $o$ adjacent to exactly three points in each of those parts and all points in the others. On $o$ and its nine neighbors in the three parts, the coloring is given by \eqref{eq:color} up to relabeling vertices and colors. Every proper extension on any such graph works.
\end{theorem}

Let $g(k)$ be the least $n$ for which every proper coloring of $K_n$ contains a rainbow $K_k$. Babai \cite{Babai} and Alon, Lefmann and R\"odl \cite{ALR} give $g(k)=\Theta(k^3/\log k)$ (see also \cite[Theorems 5.2 and 5.6]{AJMP}). A complete graph on $g(k)-1$ vertices gives $R(k)\ge g(k)$ for large $k$. Section~\ref{sec:join} shows that the ratio can stay bounded away from one along a subsequence. For the upper bound and \eqref{eq:rain} we work in the complement.

\section{A pair problem and its sharp examples}\label{sec:reduction}
On a set $V$ of $n$ points let $\cF$ be a family of forbidden sets. Call a set \emph{clean} if it contains no member of $\cF$. A graph $G$ on $V$ \emph{hits} a set if the set contains an edge of $G$. Thus $G$ hits every clean $k$-set precisely when no independent $k$-set is clean. Write
\[
 b_r(n)=\bb n2-t_r(n),\qquad b_r(n+1)-b_r(n)=\lo{n/r}.
\]
This counts the edges of $r$ disjoint balanced cliques. By Tur\'an's theorem \cite{Turan} these are the unique minimizers up to relabeling when \emph{all} $k$-sets must be hit.

\begin{theorem}\label{thm:pairs}
Fix an integer $B\ge1$. Take $d\in\{3,4\}$ and $k\ge d$. Suppose all members of $\cF$ have sizes in $[d,4]$ and for each $d\le j\le4$ every $(j-1)$-set belongs to at most $B$ members of size $j$. For $n\ge C_B k^3/\log k$, if $G$ hits every clean $k$-set but misses some $k$-set, then
\begin{equation}\label{eq:pen}
 e(G)\ \ge\ b_r(n+d-2)-(d-1)B.
\end{equation}
Some family attains equality for each $n,k,d,B$ in this range. Whenever $\cF$ contains a $d$-set, $b_r(n+d-2)-(d-1)$ edges suffice under the same conditions, giving the exact minimum for $B=1$.

If no missed set is required, the minimizers are exactly the balanced unions of $r$ cliques, with $b_r(n)$ edges.
\end{theorem}

Didin \cite[Theorem 3]{Didin} also gives the $B=1$ bound for a single forbidden $d$-set.

For partial Steiner quadruple systems ($d=4$, $B=1$) with a block, the exact penalty is $\lo{n/r}+\lo{(n+1)/r}-3$. The universal cutoff has sharp order. R\"odl and \v{S}inajov\'a \cite{RS}, see also \cite[eq.~(3)]{BLM}, give systems whose largest clean set has size $O((n\log n)^{1/3})$. For $n=\lo{ck^3/\log k}$ with $c>0$ sufficiently small this is below $k$, so no pairs are needed.

\subsection{The construction}\label{sec:star}
Put $W=\{o,w_1,\ldots,w_{d-1}\}$. Start with $r$ balanced sizes of sum $n+d-2$ and reduce the first $d-1$ by two each. Form disjoint cliques $A_1,\ldots,A_r$ of the resulting sizes on $V\setminus W$. For each $i<d$ mark a set $M_i\subset A_i$ of $B-1$ vertices, join $w_i$ to $A_i$ and join $o$ to $A_i\setminus M_i$. Take no other edges. Choose $C_B$ large enough for these marks.

Since $A_i\cup\{w_i\}$ is a clique for $i<d$, independent $k$-sets consist precisely of $o$, one point of each $U_i=\{w_i\}\cup M_i$ and one of each $A_i$ for $i\ge d$. Forbid the $B^{d-1}$ sets consisting of $o$ and one point of each $U_i$. Every $(d-1)$-set has at most $B$ completions. Enlarging a clique of size $m$ by two adds $2m+1$ edges, while our attachments add $2m-(B-1)$. This gives equality in \eqref{eq:pen}. Without marks, $W$ is the only required forbidden set and can be any prescribed forbidden $d$-set.

\subsection{A coloring on ten vertices}
\begin{proof}[Proof of \eqref{eq:rain} from Theorem~\ref{thm:pairs}]
Given a properly colored graph $J$, forbid every four-set supporting two disjoint edges of the same color. A triple has at most three completions. Choose one of its three pairs to supply the color, then at most one edge of that color meets the remaining vertex. If $J$ has no rainbow $K_k$, its complement $G$ hits every clean $k$-set. If $J$ contains a $K_k$, \eqref{eq:pen} with $d=4$ and $B=3$ gives $e(G)\ge b_r(n+2)-9$. This gives the upper bound in \eqref{eq:rain}, strictly below $t_r(n)$ for large enough $C$. The $K_k$-free case follows from Tur\'an's theorem.

In the complement of Section~\ref{sec:star} with $d=4$, $B=3$, the sets $U_1,U_2,U_3$ and $o$ induce $K_{1,3,3,3}$. Index the triples by $X_a,Y_b,Z_c$ over $\mathbb Z/3\mathbb Z$. Color each edge from $o$ in this subgraph by its other endpoint and put
\begin{equation}\label{eq:color}
 \chi(X_aY_b)=Z_{-a-b},\qquad
 \chi(Y_bZ_c)=X_{1-b-c},\qquad
 \chi(Z_cX_a)=Y_{2-c-a}.
\end{equation}
Give all other edges fresh distinct colors. At a peripheral vertex the two triples of colors are disjoint and avoid its own name, so the coloring is proper. For $a+b+c=0,1,2$, respectively, the first, second or third edge in \eqref{eq:color} repeats the opposite color in $o,X_a,Y_b,Z_c$. Every $K_k$ contains such a transversal, and at least one $K_k$ exists.
\end{proof}

\step{Proof strategy}
Section~\ref{sec:stability} finds $r$ nearly complete groups with $O(n/r)$ edges between them. Detecting a single missing edge uses the sampling lemma proved in Section~\ref{sec:samplingproof}. In Section~\ref{sec:exact} a missed $k$-set forces $d$ exceptional points whose neighborhoods give \eqref{eq:pen} and the extremal coloring. Since \eqref{eq:pen} exceeds $b_r(n)$, Tur\'an's theorem gives the last assertion of Theorem~\ref{thm:pairs}.

\section{Sampling clean sets}\label{sec:law}
For fixed $B$ it suffices to work along sequences on which
\begin{equation}\label{eq:scale}
 n=rD+b,\quad D=\lo{n/r},\quad 0\le b<r,\qquad
 n\log r/r^3\longrightarrow\infty .
\end{equation}
Otherwise arbitrarily large $C_B$ yield a sequence of counterexamples satisfying \eqref{eq:scale}. Pass to a subsequence with $r$ fixed or tending to infinity. In either case $r/D=o(1)$. All estimates are uniform over the indicated families and pools.

Each slot $i$ requests a point of $P_i\subseteq V$. Pools may overlap or repeat. Prescriptions on distinct slots are \emph{compatible} if the prescribed points lie in their pools, are distinct and form a clean set.

\begin{lemma}[Sampling]\label{lem:law}
Under \eqref{eq:scale} let $\cF$ consist of triples and quadruples, with the completion bounds of Theorem~\ref{thm:pairs} for fixed $B$. Suppose there are $O(r)$ slots and fixed $c,C>0$ such that
\begin{equation}\label{eq:pools}
 |P_i|\ge cD,\qquad
 \max_{v\in V}\sum_{i:v\in P_i}|P_i|^{-1}\le C/D .
\end{equation}
There is a distribution on distinct clean choices $(\xi_i)_i$, with $\xi_i\in P_i$, such that for each fixed $s$, uniformly over compatible prescriptions on $s$ slots,
\begin{equation}\label{eq:pin}
 \PP(\xi_i=v_i\text{ for every }i\in S)
   =(1+o(1))\prod_{i\in S}|P_i|^{-1},\qquad |S|=s .
\end{equation}
The same law works for every fixed $s$. After conditioning on boundedly many compatible prescriptions, \eqref{eq:pin} holds for jointly compatible extensions.
\end{lemma}

The conditional estimate follows by division of two relative estimates. Incompatible extensions have probability zero. Thus any event on boundedly many other slots has conditional probability at most $1+o(1)$ times its probability under independent uniform draws (the \emph{product law}). Both laws may include independent uniform marks on $[0,1]$.

\noindent\textbf{Corollary (Exact marginals).}
Under the hypotheses of Lemma~\ref{lem:law}, for all sufficiently large instances the law can also satisfy $\PP(\xi_i=x)=1/|P_i|$ for every $i$ and $x\in P_i$. This exactness is unconditional. Section~\ref{sec:exactmarginals} gives the proof.

Delcourt and Postle \cite[Theorem 1.16 and Lemma 3.5]{DP} use sparsification and short-cycle removal for matchings avoiding forbidden configurations. For pairwise conflicts, Sinity studies prescribed marginals \cite[Theorem 6.1]{SinityT} and lower bounds on the probability of avoiding conflicts \cite[Theorems 1 and 5]{SinityA}. Neither guarantee alone gives \eqref{eq:pin}. With two uniform binary choices required to differ, each allowed pair has probability $1/2$ instead of $1/4$. Here we need relative precision even for two-slot events of order $D^{-2}$.

\begin{lemma}[Avoiding events on disjoint groups of slots]\label{lem:avoid}
Condition as in Lemma~\ref{lem:law}. Partition any subset of the remaining slots into disjoint units of bounded size. On each unit specify an event depending only on its entries and marks. If their product-law probabilities $p_i$ satisfy $\sum_i p_i\le Q$ for fixed $Q$, the conditional probability of avoiding them all is $\prod_i(1-p_i)+o(1)$, uniformly.
\end{lemma}
\begin{proof}
For fixed $j$ the sum of the product-law intersection probabilities over unordered $j$-tuples of distinct units is at most $Q^j/j!$. Split each intersection by the exact choices in those slots and integrate over the marks. Jointly compatible choices contribute a total error $o(1)$ by \eqref{eq:pin}.

An incompatible choice has a repeated point or a forbidden set. Choose a witnessing entry in a unit, possible since the pins are compatible. Drop that unit's event and expose the other units and all but the witnessing entry of this unit. For each possible witness at most $\max(1,B)$ values of the last entry cause the violation. There are boundedly many witness positions for fixed $j$. Summing first over the other units and then over the designated unit gives a total at most
\[
 O_j(1/D)\,\frac{Q^{j-1}}{(j-1)!}\,O(r)=o(1).
\]
Consecutive Bonferroni truncations thus agree between the laws up to $o(1)$ for fixed $j$. Their product-law gap is at most $Q^j/j!$. Taking $j$ large before passing to the limit proves the claim.
\end{proof}

\section{A partition near equality}\label{sec:stability}
Fix a graph $G$ with no clean independent $k$-set. Write $c_J(v)=1+\deg_J(v)$ for the closed degree in $J$. We may assume
\begin{equation}\label{eq:budget}
 e(G)\le b_r(n+d-2)-(d-1)\le b_r(n)+(d-2)D .
\end{equation}
A larger count already gives \eqref{eq:pen}. We first prove the following structural statement.

\begin{lemma}\label{lem:groups}
Under \eqref{eq:scale} and \eqref{eq:budget}, there are $r$ disjoint sets $C_i$ with $|C_i|=D+O(\sqrt D)$, leaving $o(D)$ vertices outside. Only $O(D)$ edges join different $C_i$. Each vertex of $C_i$ has fewer than $D/100$ nonneighbors within $C_i$ and fewer than $D/100$ neighbors outside $C_i$.
\end{lemma}

\subsection{Extracting the groups}
Put $a=10^{-5}$, $\eta=10^{-6}$ and $K=1000$. Call a vertex low if $c_G(v)\le(1+a)D$. Among unused low vertices choose a nonempty set $S$ satisfying \emph{both}
\begin{equation}\label{eq:start}
 |S|\le (1+a)D,\qquad \min_{v\in S}c_{G[S]}(v)\ge(1-a/2)D .
\end{equation}
Stop if none exists. Starting from $S$, add unused low vertices one by one while they have at least $(1-a)D$ neighbors in the current group. Mark the resulting group used and repeat. The size condition in \eqref{eq:start} rules out starting with a union of several large disjoint cliques.

Fewer than $3aD$ vertices are added. Each member of $S$ has at most $1.5aD$ neighbors outside $S$. The first $\up{3aD}$ additions would each have at least $(1-4a)D$ neighbors in $S$, yet $3a(1-4a)>1.5a(1+a)$. Write $C_1,\ldots,C_\ell$ for the groups, $s_i=|C_i|$, $U=\bigcup_i C_i$ and $R=V\setminus U$. Thus
\begin{equation}\label{eq:group}
 (1-a/2)D\le s_i\le(1+5a)D,\qquad c_{G[C_i]}(v)\ge(1-a)D\quad(v\in C_i).
\end{equation}
A group vertex misses at most $6aD$ others in its group and has at most $2aD$ neighbors outside. Every low vertex left in $R$ has fewer than $(1-a)D$ neighbors in any group, and no subset of low vertices in $R$ satisfies both parts of \eqref{eq:start}.

\step{Accounting for the remainder}
Let $m_i^*$ count missing pairs in $C_i$, put $M=\sum_i m_i^*$, and let $E$ count edges joining distinct groups. For $v\in R$ put
\[
 x'_v=c_{G[R]}(v)/D,\qquad z_v=|N_G(v)\cap U|/D,\qquad p_v=2-x'_v-2z_v .
\]
Since $2b_r(n)+n=rD^2+2bD+b$, \eqref{eq:budget} gives
\begin{align}
 rD^2-b-2(d-2)D
 &\le 2Dn-\sum_{v\in V}c_G(v)\notag\\
 &=\ell D^2-\sum_i(s_i-D)^2+2M-2E+D\sum_{v\in R}p_v .
 \label{eq:budgetid}
\end{align}
Both ends of an edge between $U$ and $R$ are accounted for in $z_v$. Put $A=\{v\in R:p_v>0\}$, $m=|A|$ and $H=G[A]$. For $v\in A$, $z_v<1$ and no group contains more than $(1-a)D$ neighbors of $v$. Indeed, if $z_v>1-a$ then $x'_v+z_v<2-z_v<1+a$, so $v$ is low.

\subsection{An independent sample from the groups}
Use three ordered slots with pool $C_i$ for each group and $N=\up{Kn/D}$ global slots with pool $V$. By \eqref{eq:group} there are $O(r)$ slots and the pointwise sum in \eqref{eq:pools} is at most $3/((1-a/2)D)+N/n=O(1/D)$. Use Lemma~\ref{lem:law} and give each global slot an independent uniform mark.

In each group keep the first entry and also the first of the two later entries, if any, that is distinct from and nonadjacent to the first. Write $X$ for their union. Under the product law the chance of keeping a specified point in $C_i$ is at most
\begin{equation}\label{eq:keep}
 1/s_i+2\cdot 6aD/s_i^2\le 1.01/D .
\end{equation}
In the clean law each of the two opportunities to gain an extra point has probability $(1+o(1))2m_i^*/s_i^2$ by \eqref{eq:pin}. Their intersection has probability at most $(1+o(1))(2m_i^*/s_i^2)(6aD/s_i)$. By \eqref{eq:group}, the gain is at least $3m_i^*/D^2$ in expectation, even for $m_i^*=1$. For each edge between groups the probability of keeping both ends is at most $1.1/D^2$ by the six-slot upper bound and \eqref{eq:keep}. Delete one endpoint per such edge present. The remaining independent set has expected size at least
\begin{equation}\label{eq:groupsgain}
 \ell+(3M-1.1E)/D^2.
\end{equation}
We will avoid neighbors of the original $X$ in all later selections.

\step{Avoiding a group neighbor}
For $v\in A$ put $z_i=|N_G(v)\cap C_i|/D$ and $z=\sum_i z_i=z_v$. Let $\sigma(v)$ denote the product-law probability that $X$ avoids all neighbors of $v$. We have $\sigma(v)\ge1-1.05z$ by \eqref{eq:keep}. When $z>0.8$, writing $u=1-z$, we also have
\begin{equation}\label{eq:sigma}
 \sigma(v)\ge u^2+0.2a,\qquad \sigma(v)\ge0.23\max(a,u).
\end{equation}
If all $z_i\le1/2$, independence gives $\sigma(v)\ge\prod_i(1-1.05z_i)\ge\exp(-1.05/0.475)>0.10$, using $\log(1-y)\ge-y/(1-y)$. Otherwise one group has $z_i=w>1/2$. Avoid the other groups with probability at least $0.475$. In this group require that the first point be a nonneighbor and that neither later point qualify as an extra. Since $w\le1-a$,
\[
 \sigma(v)\ge 0.475\frac{1-w-a/2}{1+5a}
    \left(1-\frac{12a}{1-a/2}\right)\ge0.46(1-w-a/2).
\]
This is at least $0.23\max(a,u)$. For $u\le a$ we have $0.23a\ge u^2+0.2a$, and on $[a,0.2]$ the function $0.46(u-a/2)-u^2$ is increasing and exceeds $0.2a$ at $a$.

\subsection{A strict gain on the remainder}
For related improvements of the Caro--Wei bound in Tur\'an stability see Kelly and Postle \cite{KP}. Here we need a gain inside a sample constrained by $\cF$. For $v\in A$ put $x=c_H(v)/D$ and suppress subscripts on $x',z,u$. Thus $0<x\le x'<2$. From the global slots take the points in $A$ with smallest mark among the sampled points in their closed $H$-neighborhoods. Then discard neighbors of $X$. The resulting set $I_0$ is independent.

Pin one global slot to $v$ with mark $t$. A group is bad if it keeps a neighbor of $v$. A different global slot is bad if it meets the closed neighborhood of $v$ in $H$ with mark below $t$. The sum of the product-law probabilities is at most $1.05z+(N-1)txD/n=O(1)$. Lemma~\ref{lem:avoid} gives avoidance probability $\sigma(v)(1-txD/n)^{N-1}+o(1)$. Integrate over $t$ and sum over the disjoint choices of the pinned slot. Each pin has probability $(1+o(1))/n$, and $ND/n$ is bounded. Hence, uniformly in $v$,
\begin{equation}\label{eq:remainder}
 D\PP(v\in I_0)=\sigma(v)\frac{1-(1-xD/n)^N}{x}+o(1)
 \ \ge\ \sigma(v)\frac{1-e^{-Kx}}{x}+o(1).
\end{equation}

Let $A_0$ consist of the vertices of $A$ satisfying $|x-1|\le\eta$, $z\le\eta$ and $x'-x\le\eta$. They are low since $x'+z\le1+3\eta$. The main lower bound in \eqref{eq:remainder} is at least $p_v-10^{-40}$ everywhere, with a further gain of $\eta^2/10$ outside $A_0$. Indeed, if $x\ge0.1$, dropping the exponential costs at most $10e^{-100}<10^{-40}$ and
\[
 \frac{\sigma(v)}{x}-p_v
 =\frac{(x-u)^2+\sigma(v)-u^2}{x}+(x'-x).
\]
Use \eqref{eq:sigma} for $z>0.8$. Otherwise $\sigma(v)-u^2\ge z(0.95-z)\ge0.15z$. Outside $A_0$ at least one of $x'-x>\eta$, $z>\eta/2$ and $|x-u|>\eta/2$ holds. For $x<0.1$, the lower bound before the error in \eqref{eq:remainder} is at least $9\sigma(v)$ by monotonicity. When $z\le0.8$, $9(1-1.05z)-2u\ge1$. When $z>0.8$, \eqref{eq:sigma} gives $9\sigma(v)-2u\ge0.07a$. This proves the claim.

\step{Additional selections along induced paths}
For any $w\in A_0$ either $w$ has at least $\eta D$ neighbors in $A\setminus A_0$, or its closed neighborhood in $H[A_0]$ has at least $\eta^2D^2$ missing pairs. Otherwise this neighborhood has size between $(1-2\eta)D$ and $(1+\eta)D$. Delete the at most $2\eta D$ vertices incident with more than $\eta D$ missing pairs there. The remaining low vertices have internal closed degree at least $(1-5\eta)D=(1-a/2)D$, and their number is at most $(1+\eta)D\le(1+a)D$. This contradicts termination under \emph{both} conditions in \eqref{eq:start}.

Consider an ordered induced path $v,w,u$ in $H[A_0]$ whose three vertices are clean. Put $\tau=1/(40K)$. Require the following event.
\begin{itemize}
\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\item The points $u,w,v$ occur in global slots with marks in $[0,\tau)$, $[\tau,2\tau)$, $[2\tau,3\tau)$ respectively.
\item Every other global entry meeting the union of their three closed $H$-neighborhoods has mark greater than $3\tau$, and $X$ contains no neighbor of $v$.
\end{itemize}
For three fixed distinct global slots the first condition has probability $(1+o(1))(\tau/n)^3$. Given these pins and marks the union has size at most $6D$. By the conditional upper bound from Lemma~\ref{lem:law}, the probability of a violation by another slot is at most $(1+o(1))18\tau(N-3)D/n\le0.45+o(1)$ in total. By \eqref{eq:keep}, applied to each group after pinning, the chance of a neighbor of $v$ in $X$ is at most $1.05\eta$. Summing over the disjoint choices of slots gives event probability at least
\[
 (1+o(1))\,0.54 N(N-1)(N-2)(\tau/n)^3>10^{-6}/D^3,
\]
since $N\ge Kn/D\ge2000$.

Add $v$ on this event. It was excluded from $I_0$ by $w$, which was itself excluded by $u$. Every other globally sampled $H$-neighbor of $v$ has a larger mark than $v$, so none belongs to $I_0$. Two added endpoints cannot be adjacent, by the third mark interval and the neighborhood condition. For fixed $v$, the second interval singles out $w$ in $N_H(v)$ and the first singles out $u$ in $N_H(w)$. Thus the events for that endpoint are disjoint.

If $|A\setminus A_0|\ge\eta m/10$, the gain in \eqref{eq:remainder} averages at least $\eta^3/100$ before errors, in units scaled by $D$. Otherwise fewer than $m/5$ vertices of $A_0$ have at least $\eta D$ neighbors in $A\setminus A_0$, since $\Delta(H)<2D$. At least $m/2$ centers then supply at least $2\eta^2D^2$ ordered paths each. At most $2BD$ per center are forbidden triples, as the center and first endpoint determine at most $B$ completions. Thus at least $\eta^2D^2$ clean paths per such center remain eventually. The average gain for $m>0$ is at least
\[
 \min\{\eta^3/100,\ 10^{-6}\eta^2/2\}-10^{-40}-o(1)>10^{-22}.
\]
In both cases the expected count from $A$ is at least $(\sum_{v\in A}p_v+10^{-22}m)/D$, also valid if $m=0$.

\begin{proof}[Conclusion of Lemma~\ref{lem:groups}]
The selected set is independent and lies in a single clean sample. Its size is at most $r$. Combining \eqref{eq:groupsgain} and \eqref{eq:budgetid} with $\sum_A p_v\ge\sum_R p_v$ gives
\begin{align*}
 r &\ge \ell+\frac{3M-1.1E}{D^2}+\frac{\sum_{v\in A}p_v+10^{-22}m}{D}\\
 &\ge r+\frac{\sum_i(s_i-D)^2+M+0.9E-b-2(d-2)D}{D^2}+\frac{10^{-22}m}{D}.
\end{align*}
It follows that $m=O(1)$ and $M,E,\sum_i(s_i-D)^2$ are all $O(D)$. The first line gives $\ell\le r$ by integrality. Since $\sum_R p_v\le 2m$, \eqref{eq:budgetid} gives $\ell\ge r$ in the same way. Consequently $s_i=D+O(\sqrt D)$ and $|R|\le b+O(\sqrt{rD})=o(D)$ by Cauchy--Schwarz. The degree bounds follow from \eqref{eq:group} and lowness.
\end{proof}

\section{From a missed set to an exact deficit}\label{sec:exact}
For $S\subseteq V$ let $F(S)$ consist of the indices $i$ for which fewer than $D/100$ vertices of $C_i$ remain after excluding $S$ and its neighbors. Say $S$ \emph{blocks} these groups. The map $F$ is monotone. For each clean independent $S$ of size $1\le s\le d$,
\begin{equation}\label{eq:blocking}
 |F(S)|\ge s.
\end{equation}
Indeed, otherwise take $r+1-s$ unblocked groups and use their remaining points as pools. Add $s$ whole-set slots pinned to $S$. The disjoint pools and these extra slots satisfy \eqref{eq:pools}. Under Lemma~\ref{lem:law} each particular edge between the groups occurs with probability at most $(1+o(1))10^4/D^2$. There are $O(D)$ such edges. A clean independent extension to size $k$ therefore exists, a contradiction.

\subsection{Counting edges between parts}
Give every group vertex its group's index as label. It blocks that group by Lemma~\ref{lem:groups}. Give every vertex in $R$ any label it blocks by itself, using \eqref{eq:blocking}. These labels partition $V$ into $r$ parts. Let $P$ count edges between parts and $J$ missing pairs within parts.

A missing pair in a part blocks an additional group by \eqref{eq:blocking}. Its endpoints send at least $0.98D$ edges to that group since the group has size $D+O(\sqrt D)$. At least one endpoint therefore sends at least $0.49D$ edges to groups outside its own part. All such vertices lie in $R$ by Lemma~\ref{lem:groups}, so there are at most $P/(0.49D)$ of them, counting edges from $R$ to groups only once. Each misses fewer than $D/100$ members of its own group and at most $|R|$ others in its part. Hence
\[
 J\le(0.01+o(1))P/0.49,\qquad
 P-J\le (d-2)D .
\]
The second inequality follows from \eqref{eq:budget} since the cliques on those parts would cost at least $b_r(n)$. In particular
\begin{equation}\label{eq:P}
 P<1.05(d-2)D.
\end{equation}

\begin{lemma}\label{lem:merge}
Suppose $G$ misses a $k$-set. There is an independent forbidden $d$-set $W$ and a set $\cL=F(W)$ of $d-1$ labels with the following properties. After deleting $W$ every part is a clique. Every independent $d$-set with all labels in $\cL$ is forbidden.
\end{lemma}
\begin{proof}
Fix a missed $k$-set $I$. When a set $S$ of at most $d$ points blocks a group $C_j$ whose index is absent from its labels, call the edges from $S$ into $C_j$ a \emph{charge}. Each charge contains at least $0.98D$ edges between parts. For sources in $I$, charges to different targets are disjoint because $I$ is independent. Charges to the same target from disjoint sources are disjoint too. By \eqref{eq:P} we cannot have $d-1$ disjoint charges.

Start with the singleton partition of $I$. Each piece $S$ has a list of $|S|$ distinct indices in $F(S)$ including all its labels, initially just its own label. The lists have $k$ entries from $r=k-1$ indices, so two intersect. Merge two pieces with intersecting lists. The union of their lists lies in $F(S)$ for the new piece $S$ and has at most $|S|-1$ indices. Add indices from $F(S)$ to reach size $|S|$, or stop if this is impossible. Each newly added index gives a charge, since every label is already included.

These charges are disjoint. Sources in the successive partitions are nested or disjoint, and a larger piece retains all earlier indices of the pieces it contains. Thus a target cannot be charged twice from nested sources. Each successful merge uses at least one charge and leaves two intersecting lists somewhere in the partition. After $t$ successful merges the current partition $\mathcal P$ satisfies $\sum_{S\in\mathcal P}(|S|-1)=t$, since each merge increases the sum by one. Thus for $t\le d-2$ any two pieces have combined size at most $t+2\le d$. Success on all $d-1$ attempts would therefore give $d-1$ disjoint charges, a contradiction.

The failing piece $W$ has $|F(W)|<|W|$. By \eqref{eq:blocking} and the minimum forbidden size it has size $d$ and is itself forbidden. Its construction needed all $d-1$ attempts. The first $d-2$ merges each gave one charge with source in $W$ and target in $\cL=F(W)$. Every $(d-1)$-subset of $W$ is clean, whence $|\cL|=d-1$. All labels of $W$ lie in $\cL$.

A missing pair within one part outside $W$ would give an additional charge by \eqref{eq:blocking}. Its overlap with all previous charges is at most $2d$ edges, joining the pair to $W$, still impossible by \eqref{eq:P}. Finally a clean independent $d$-set with labels in $\cL$ would block a group outside $\cL$. This additional charge has an endpoint outside those labels on every edge, whereas all earlier charges lie entirely within them. This again contradicts \eqref{eq:P}.
\end{proof}

\subsection{One point cannot be the sole neighbor}
Let $A_i$ now denote the part of label $i$ after deleting $W$, with size $m_i=D+o(D)$. Put $U_*=\bigcup_{i\in\cL}A_i$ and $t(v)=|N_G(v)\cap W|$ for $v\in U_*$. Define
\[
 L_-=\sum_{v\in U_*}(2-t(v))_+,\qquad
 L_+=\sum_{v\in U_*}(t(v)-2)_+,
\]
where $x_+=\max(x,0)$. Let $P_0$ count edges between different $A_i$. By Lemma~\ref{lem:merge} and the identity $\bb{m+2}2=\bb m2+2m+1$,
\begin{align}
 e(G)&\ge\sum_{i=1}^r\bb{m_i}2+2\sum_{i\in\cL}m_i+P_0+L_+-L_- \notag\\
 &\ge b_r(n+d-2)-(d-1)+P_0+L_+-L_- .
 \label{eq:enlarge}
\end{align}
Here we enlarge the $d-1$ indicated classes by two, giving total size $n-d+2(d-1)=n+d-2$.

Every $v$ with $t(v)\le1$ has at least $2-t(v)$ different $(d-1)$-subsets of $W$ avoiding its neighbors. Each forms a forbidden $d$-set with $v$ by Lemma~\ref{lem:merge}, and each already has one completion within $W$. Thus $L_-\le d(B-1)$. By \eqref{eq:budget} and \eqref{eq:enlarge}, $P_0+L_+\le L_-$. In particular $P_0=O_B(1)$ and all but $O_B(1)$ points of $U_*$ have exactly two neighbors in $W$.

For each $i\in\cL$ choose a pair $Q_i\subset W$ that occurs as the neighborhood in $W$ of $\Omega(D)$ vertices of $A_i$. Such a pair exists by pigeonholing the $D+o(D)$ vertices of type $t=2$ among $\bb d2$ pairs. Among these $d-1$ pairs, counted with multiplicity, two from different classes share a point $x$ since $2(d-1)>d$. We claim that
\[
 N_G(v)\cap W\not\subseteq\{x\}\quad\text{for every }v\in U_* .
\]
Otherwise choose one of those two classes different from the class of $v$, say $A_i$. All but $O_B(1)$ points $y\in A_i$ with neighborhood $Q_i$ in $W$ are nonadjacent to $v$. Thus
\[
 \{v,y\}\cup(W\setminus Q_i)
\]
is an independent $d$-set with labels in $\cL$ and so is forbidden. This gives $\Omega(D)$ completions of the fixed $(d-1)$-set $\{v\}\cup(W\setminus Q_i)$, contradicting the bound $B$.

It follows that $t(v)=0$ never occurs, and a sole neighbor can be any of at most $d-1$ points of $W$. For each such point $w$ at most $B-1$ vertices have it as sole neighbor, by applying the completion bound to $W\setminus\{w\}$. Hence $L_-\le(d-1)(B-1)$. Substitution in \eqref{eq:enlarge} proves \eqref{eq:pen}, and completes the proof of Theorem~\ref{thm:pairs} subject to Lemma~\ref{lem:law}.

\subsection{Which graphs attain equality?}\label{sec:equality}
We now specialize to $d=4$ and $B\ge2$. For every family in Theorem~\ref{thm:pairs}, equality in \eqref{eq:pen} forces the graph of Section~\ref{sec:star} and all its $B^3$ indicated fours in $\cF$. Conversely this suffices. Any three of the balanced sizes may be reduced.

Indeed, equality forces $L_-=3(B-1)$, $P_0=L_+=0$, and equality in both lines of \eqref{eq:enlarge}. Thus the enlarged sizes balance, there are no edges from $W$ to the other $r-3$ parts, and each point of $W\setminus\{x\}$ occurs as sole neighbor of exactly $B-1$ vertices in $U_*$. Relabel the parts in $\cL$ as $1,2,3$.

If $w\ne x$ belongs to $Q_i$, every vertex of $U_*$ with sole neighbor $w$ in $W$ must belong to $A_i$. Otherwise the same fixed-triple argument with $W\setminus Q_i$ gives too many completions. Since $B-1>0$, each of these three points $w$ occurs at most once among the $Q_i$. The three pairs have six incidences, so $x$ occurs three times and each other point once. Write $o=x$ and $Q_i=\{o,w_i\}$. Let $M_i\subset A_i$ be the $B-1$ vertices with sole neighbor $w_i$ and put $U_i=\{w_i\}\cup M_i$. All $B^3$ transversals consisting of $o$ and one point from each $U_i$ are independent and thus forbidden by Lemma~\ref{lem:merge}.

Take $v\in A_i\setminus M_i$ for $i\le3$. It has two neighbors in $W$. One is $o$, since otherwise $o$ and a marked point from each of the other two classes would have $v$ as a completion in addition to all $B$ points of $U_i$. If its second neighbor is $w_j$ with $j\ne i$, choose $z\in M_j$ and let $h$ be the third index. The triple $v,w_i,z$ forms an independent four with every vertex of frequent type $Q_h$ in $A_h$. This is again impossible by Lemma~\ref{lem:merge}. Hence every attachment is as claimed.

\step{Rigidity of the coloring}
Apply this result with $B=3$ to the complement of a graph attaining \eqref{eq:rain}. Deleting $o$ leaves a complete $r$-partite graph in which the three parts $A_i\cup\{w_i\}$ have the corresponding balanced sizes on $n+2$ reduced by one. This gives the graph of Theorem~\ref{thm:main}. Each of the $27$ transversals of $o,X,Y,Z$ is forbidden and thus has a repeated color. Call the nine edges from $o$ to $X,Y,Z$ spokes. Each repetition matches one of the $27$ edges between $X,Y,Z$ with an opposite spoke. Since spokes have distinct colors, any one of the $27$ edges can account for at most one transversal. Consequently each accounts for exactly one, and every transversal has exactly one repetition.

Name the spoke colors by their endpoints. For the edge type $XY$ take the triples $(a,b,c)$ for which $X_aY_b$ has color $Z_c$, and likewise for $YZ$ and $ZX$. Within each type, any two indices determine the third by properness and the three available colors. We obtain three Latin squares, all written as functions of $(a,b)$ with value $c$, whose sets of triples are disjoint.

Normalize the first to $c=-a-b$ by relabeling. Indeed in order three the first row and first column can be so arranged, and they determine the square. In either remaining square each row differs from the corresponding row of the first by a fixed nonzero shift, since the only fixed-point-free permutations of three symbols are the two cyclic shifts. The same holds in each column. The shift must therefore be constant on the square. The two shifts are $1$ and $2$. Negating all three indices if necessary gives exactly \eqref{eq:color}. Permuting inside a $U_i$ preserves the full underlying graph. Every proper extension works, since all target cliques contain a transversal. This proves the classification in Theorem~\ref{thm:main}.

\section{Proof of the sampling lemma}\label{sec:samplingproof}
We prove a weighted version to allow a final adjustment of the marginals. Write $u_i$ for the uniform law on $P_i$. Let $w_i$ be probability vectors on these pools with $u_i/2\le w_i\le 3u_i/2$ coordinatewise, extended by zero outside their pools. We construct a law $\mu_w$ on distinct clean choices satisfying
\begin{equation}\label{eq:weighted}
 \mu_w(\xi_i=x_i,\ i\in S)=(1+o(1))\prod_{i\in S}w_i(x_i)
\end{equation}
uniformly over these weights and all compatible prescriptions of each fixed size. All algorithm parameters are independent of the weights and prescriptions. By \eqref{eq:pools}, after decreasing $c$ and increasing $C$ by fixed factors, we have
\[
 \max_{i,x} w_i(x)\le 1/(cD),\qquad \max_x\sum_i w_i(x)\le C/D.
\]

It suffices to prove \eqref{eq:weighted} for forbidden fours. To handle triples adjoin a point $\rho$, replace each forbidden triple $A$ by $A\cup\{\rho\}$ and keep the original fours. Each triple now has at most $B+1$ completions. Add a slot uniform on the enlarged ground set and leave the other pools and weights unchanged. The size parameter $D$ changes by at most one and the weight bounds still hold with fixed constants. Condition the resulting law on the extra slot choosing $\rho$ and then drop it. A compatible prescription of size $s$ extends compatibly by this pin. Dividing the estimates of orders $s+1$ and $1$ cancels the factor $1/(n+1)$ with relative error $o(1)$. We make the marginal adjustment only after this conditioning.

For $r\le D^{1/5}$ use independent draws from $w_i$ conditioned to be distinct and clean. Even after compatible pins the probability of a violation is $O((r^2+r^4)/D)=o(1)$, by revealing an unpinned entry of each possible violation last. This gives \eqref{eq:weighted} by division. In the remaining case $r\to\infty$.

We shorten each pool to a random list and prune cells causing short cycles. This step must work even when a few cells have specified values. We then select one cell in each list, using a process that makes reciprocal live list sizes into martingales for prescribed choices.

\subsection{Random lists and short cycles}
By \eqref{eq:scale}, $n^2/D^3=o(\log r)$. Choose an integer $L$ and a deterministic $\beta\ge1$ such that
\begin{equation}\label{eq:L}
 1+\log\log r+n^2/D^3=o(\log L),\qquad
 \log L=o(\log r),\qquad
 1+n^2/D^3=o(\beta),\quad\beta=o(\log L).
\end{equation}
For example take $\log L$ to be the geometric mean of $1+\log\log r+n^2/D^3$ and $\log r$, up to rounding, and take $\beta$ to be the geometric mean of $1+n^2/D^3$ and $\log L$. Thus $L=r^{o(1)}$ and every fixed power of $\log r$ is $L^{o(1)}$.

Sample $L$ cells per slot, all independently, with law $w_i$ in slot $i$. Reject any duplicate point anywhere. A \emph{constraint} consists of four cells in distinct slots whose values form a forbidden four. Its support is the set of its four slots. Use the incidence graph of slots and constraints, so distinct constraints can initially have the same support. A cycle of length $g$ means a simple incidence cycle of length $2g$.

For $g=2,3,4$ in order, simultaneously mark the cells used by the two consecutive constraints at every junction slot of every current $g$-cycle. Remove the marked cells and all incident constraints before the next phase. A junction is a slot on the incidence cycle itself. In particular, cells used away from the junctions need not be removed. Reject if any slot has lost more than $\log L$ cells or if any surviving cell occurs in more than $\beta L^3$ constraints. Join slots in an auxiliary graph when they share a surviving constraint.

\begin{lemma}[Prescribed cells]\label{lem:prune}
Prescribe the values of $s$ cells on distinct slots, compatibly, for any fixed $s\ge0$. With failure probability at most $r^{-1+o(1)}$, the lists are accepted, all prescribed cells survive, and the prescribed slots have pairwise distance greater than two in the auxiliary graph. The procedure itself does not use the prescriptions.
\end{lemma}
\begin{proof}
Call slots with a prescribed cell special and all others ordinary. Before any rejection, all other cells still have their product law. By the aggregate weight bound, each sample value has expected multiplicity at most $CL/D$ among the other random cells. Including comparisons with the prescribed points, the duplicate probability is $O(rL^2/D)\le r^{-1+o(1)}$.

\step{Counting extensions}
Expose all cells of a bounded number of slots. An additional constraint meeting $j$ exposed slots and introducing $4-j$ new ordinary slots, $1\le j\le3$, has conditional expected count at most
\begin{equation}\label{eq:extend}
 O\big(L^j n^{3-j}(CL/D)^{4-j}\big)
    =O(L^4 r^{3-j}/D)\le r^{1-j+o(1)} .
\end{equation}
Choose the old cells, then $3-j$ further points freely and the last point in at most $B$ ways. For each new point the sum of its cell probabilities over new slots is at most $CL/D$. Distinct new slots are independent. We sum over labeled histories of constraints, exposing the new slots after each step. No estimate conditions on the failure of another search.

The expected total number of constraints is at most $r^{1+o(1)}$. For ordinary slots start with one of $O(r)$ roots and use \eqref{eq:extend} with $j=1$. For constraints meeting special slots, first expose those slots and use \eqref{eq:extend} with $j=1,2,3$. A constraint entirely on special slots uses an unprescribed cell by compatibility and has total expected count $O_s(L^4/D)$ by revealing that cell last. Parallel supports also have probability at most $r^{-1+o(1)}$. Orient any two different constraints on the same support so that the second uses a differing unprescribed cell. For this count expose only the four required cells of the first constraint. For each of at most $L^4$ index choices for the second, reveal the differing cell last at cost at most $B/(cD)$. Multiply by the expected total count just obtained.

\step{Cycles on ordinary slots}
Here all slots in the cycle supports are ordinary. From one ordinary slot explore at most eight constraints on ordinary slots, each meeting an old slot and introducing at least one new slot. Except with probability $r^{-1+o(1)}$, no such history has a step with $j=3$ or two steps with $j=2$. This follows by multiplying \eqref{eq:extend} over the steps and summing over $O(r)$ roots.

At the phase for length two, two intersecting supports on such a cycle therefore share exactly two slots. At later phases the cycles are loose, meaning that consecutive supports share exactly their junction and there are no further intersections. Any further intersection would give a shorter cycle. Fix a junction and a cycle of the current phase through it, on a set $S$ of at most twelve slots. Explore this cycle from the junction, closing with a step $j=2$.

Every constraint incident to this same junction on another such cycle in this phase lies entirely in $S$. Otherwise, if it meets $S$ twice or three times, expose it next for a contradiction. If it meets $S$ only at the junction, explore the other cycle starting with the other incident constraint and leave this one last. Skip constraints that add no new slots. Its two private slots are still new while both junctions are old, giving a second $j=2$ step within eight steps. At the fixed junction $i$, each such constraint marks one cell. Since supports are distinct, the three other slots in $S\setminus\{i\}$ determine the constraint, so at most $\binom{|S|-1}{3}$ cells are marked there. This reasoning applies to any surviving subfamily satisfying the earlier cycle exclusions.

\step{Cycles touching special slots}
With all special slots treated as exposed, \eqref{eq:extend} and the all-special estimate exclude any constraint meeting at least two special slots, at cost $r^{-1+o(1)}$. Count a constraint meeting one special slot by \eqref{eq:extend} with $j=1$. A second constraint sharing at least two slots and introducing an ordinary slot costs a further factor at most $r^{-1+o(1)}$. Excluding parallel supports, the only remaining overlap of size at least two consists of two different special slots and three shared ordinary slots. Such overlaps can occur. Only shared ordinary slots are junctions, and each ordinary slot occurs in at most one constraint through any particular special slot, by the exclusions just made. These cycles therefore cost at most $s$ cells per ordinary slot and none at special slots.

In a later loose cycle touching a special slot, begin with a constraint containing that slot. Each intermediate constraint introduces an ordinary slot. The closing constraint has two private slots, at least one ordinary, and meets at least two old slots. Thus \eqref{eq:extend} bounds the total probability by $r^{-1+o(1)}$. A two-edge path between special slots after the length-two phase has the same bound, since its second edge meets the shared slot and another special slot. For cycles of length $\ell\in\{2,3,4\}$ on ordinary slots, $|S|\le 3\ell$. Hence an ordinary slot loses at most $\binom{5}{3}+\binom{8}{3}+\binom{11}{3}+s=231+s<\log L$ cells for large $r$. This proves the loss and distance assertions.

\step{Cell degrees}
After pruning, the constraints at a fixed cell use disjoint triples of other slots. At most $s$ of these triples touch special slots. Condition on the central cell's value. Before pruning, the expected number of unordered collections of $q=\lo{\beta L^3/2}$ constraints there with disjoint ordinary triples is at most
\[
 \frac{(C_1 L^3 n^2/D^3)^q}{q!}.
\]
For each arm use the count in \eqref{eq:extend} with the central cell fixed, and use conditional independence on disjoint triples. This bound is at most $(O(n^2/(\beta D^3)))^q$. Since $q\gg\log r$ and the base tends to zero, a union bound over $O(rL)$ cells suffices.
\end{proof}

\subsection{An equalized random process on the pruned lists}
Fix any accepted instance. The list sizes are between $L-\log L$ and $L$, the cell degrees are at most $\beta L^3$, and cycles of lengths two, three and four are absent. No information about prescriptions is used. We show that with probability $1-r^{-\omega(1)}$ the following process assigns all slots. Here $r^{-\omega(1)}$ denotes a quantity smaller than every fixed power of $1/r$.

Set $h=r^{-10}$ and run ticks of length $h$ up to time $T=h\up{(\log r)^2/h}$. With $t$ the time at the start of a tick, set
\[
 \lambda(t)=\tfrac{1}{100}(\log L)e^{-t/2}+L^{-0.1},\qquad
 p(0)=1,\qquad p(t+h)=p(t)(1-h\lambda(t)).
\]
By \eqref{eq:L}, $T=L^{o(1)}$. Summing the logarithms of the factors gives $-\log p(t)\le(0.02+o(1))\log L$ throughout, so $p(t)\ge L^{-0.03}$.

Each unassigned slot has an outcome of probability $h$ in which it chooses a uniformly random live cell and retires. When three slots of a constraint have chosen its indicated cells, kill the fourth cell if it is live in an unassigned slot. Carry out all such killings triggered by the assignment. This prevents the selection of a complete constraint.

For each live cell $v$ let $h q_v$ be its probability of death due to an assignment in another slot in this tick. If $q_v>\lambda(t)$ for any $v$, stop with failure before the tick. Otherwise add an outcome of probability $h(\lambda(t)-q_v)$ that kills just $v$. The slot assignments and all additional single deaths are mutually exclusive outcomes, with the remaining probability assigned to no change. They fit since $O(hrL(1+\lambda(t)))=o(1)$. Retirement of a cell's own slot is distinct from death. Each live cell now dies with probability exactly $h\lambda(t)$.

\step{List size and load}
Write $m=Lp(t)$. An unassigned slot $i$ is active. Let $Y_i$ be its live size and $Y_{\min}$ the minimum over active slots whenever any remain. For each cell $v$ in that slot, even a dead one, consider the constraints through $v$. Call the other three slots of a constraint its leaves. A branch contributes if every assigned leaf has matched its indicated cell and every unassigned leaf has its indicated cell live. For $j=1,2,3$ let $X_j(v)$ count these branches with $j$ unassigned leaves. Track only
\[
 R_i=Y_i/m,\qquad
 W_v=\sum_{j=1}^3 (4/m)^j X_j(v).
\]
At each tick boundary, including the terminal one, perform the following tests before evaluating the rates. Stop with failure if any active slot has $|R_i-R_i(0)|>L^{-1/5}$ or any cell there has $W_v>\lambda(t)$. For the tracked variables of a retiring slot only, hold the raw counts unchanged for its retirement tick, rescale once and then freeze. Other slots incorporate every death. Include the tick leading to a stop, then freeze all variables. Fail also if any slot remains unassigned at time $T$.

Initially $R_i=1-O(\log L/L)$ and $W_v\le64\beta<\lambda(0)$ for large $r$. Before a stop $Y_{\min}\ge0.9m$, so for each live cell
\[
 q_v\le X_1(v)/Y_{\min}\le W_v/3.6<\lambda(t).
\]
Thus the artificial death rates are feasible as long as these bounds hold.

\step{Local changes}
Branches at the center slot have disjoint leaf slots since there are no length-two cycles. One assignment kills at most one cell in any other slot. A leaf assignment cannot kill a relevant cell at a different leaf while the center is unassigned. Its own branch cannot kill a leaf with the center still unassigned. A different killing constraint would repeat a pair of slots or form a triangle through the center. An assignment outside the star killing relevant cells at two leaves would need two killing constraints. They would form a cycle of length three for leaves in one branch, or four for leaves in different branches. Neither killing constraint can use the unassigned center. A single artificial death affects only one cell. Thus at most one branch changes per tick for each tracked center.

\step{Drift}
All expectations condition on the current history. Since $\E[\Delta Y_i]=-h\lambda Y_i$ with the retirement convention, $R_i$ is a martingale. Put $\alpha=4/m$ and consider a contributing branch of weight $\alpha^j$. For each unassigned leaf, retirement and death of its indicated cell have respective probabilities $h$ and $h\lambda$. These events are mutually exclusive within the branch. A death suppressed by the center retirement convention must use this very branch, hence costs at most $h/Y_{\min}$ per leaf.

When an assignment matches its indicated cell, the branch contributes at the old scale with weight $\alpha^{j-1}$ for $j\ge2$, and zero for $j=1$. The matching probability per leaf is at most $h/Y_{\min}$. The rescaling factor for a match is at most $(1-h\lambda)^{-j}$. Thus the expected next weight divided by $\alpha^j$ is at most
\[
 (1-h\lambda)^{-j}
 \left[1-jh(1+\lambda-1/Y_{\min})
       +\frac{jh\,\mathbf 1_{\{j\ge2\}}}{\alpha Y_{\min}}\right]
 \le 1-0.6h .
\]
Indeed $\alpha Y_{\min}\ge3.6$, $1/Y_{\min}=o(1)$ and $h\lambda^2=o(1)$. No previously discarded branch can reappear. Summing gives $\E[W_v(t+h)]\le(1-0.6h)W_v(t)$ on active ticks.

\subsection{Concentration and stopping}
For either variable subtract its conditional drift and sum the centered differences. To bound a single difference, first measure the raw change using the old scale. Its absolute value is $O(1/m)$, since at most one branch changes and a surviving match has new exponent at least one. For $W_v$ its conditional mean absolute value is at most
\[
 \sum_{j=1}^3 X_j(v)\,jh
 \left((1+\lambda)\alpha^j+
 \frac{\mathbf 1_{\{j\ge2\}}\alpha^{j-1}}{Y_{\min}}\right)
 =O\big(h(1+\lambda)W_v\big).
\]
For $R_i$ the corresponding bound is $h\lambda R_i$. Put $m'=Lp(t+h)$. The random parts of the increments are $\sum_j(4/m')^j\Delta X_j$ and $\Delta Y_i/m'$ respectively, since rescaling the old counts is deterministic. Each term in the absolute-change estimates above incurs a factor at most $(1-h\lambda)^{-3}$. The conditional variance is at most the second moment of the random part, bounded by its maximum absolute value times its conditional mean absolute value. Using $W_v\le\lambda$ and $R_i\le 2$ before stopping, both martingales have jumps $O(L^{-0.97})$ and total predictable variance
\[
 O\left(\sum_{t<T} \frac{h(1+\lambda(t))^2}{m(t)}\right)
 \le L^{-0.97+o(1)},
\]
since $T=L^{o(1)}$ and $m\ge L^{0.97}$. Freedman's inequality \cite[Theorem 1.1]{Tropp} applied to both signs gives a maximal noise bound $L^{-1/4}$ except with probability at most $2\exp(-L^{0.4})$ per variable. A union bound over $O(rL)$ variables gives total failure probability $r^{-\omega(1)}$.

\step{No early stop}
On this event the $R_i$ test cannot fail. Iterating the drift for $W_v$ up to and including its last active tick weights the noise differences by increasing geometric weights in $[0,1]$. Summation by parts bounds their sum in absolute value by twice the maximal absolute partial sum. Thus, through that tick,
\[
 W_v(t)\le64\beta e^{-0.6t}+2L^{-1/4}<\lambda(t),
\]
since $\beta=o(\log L)$ and $\lambda(t)=0.01(\log L)e^{-t/2}+L^{-0.1}$. Frozen values need the bound only through freezing. Finally the probability of an unassigned slot at $T$ with no earlier stop is at most $O(r)(1-h)^{T/h}=r^{-\omega(1)}$. This proves the required failure estimate.

\subsection{Exact martingales for prescribed cells}
Fix $s$ surviving cells whose slots have pairwise distance greater than two in the auxiliary graph. Give target $i$ the factor $f_i=1/Y_i$ while it is live in an unassigned slot, $1$ if chosen and $0$ if it dies or a different cell is chosen in that slot.

The factors use actual outcomes through retirement and freeze after failure. For a live target in an active slot before failure, $y=Y_i\ge Y_{\min}\ge0.9Lp\ge2$ for large $L$ by the stopping rule and $p\ge L^{-0.03}$. Deaths in that slot are mutually exclusive. The conditional mean of its next factor is
\[
 \frac{1-h-yh\lambda}{y}+\frac h y
      +\frac{(y-1)h\lambda}{y-1}=\frac1y.
\]
The three terms account for no change there, choosing the target, and losing a different cell there. Losing the target or choosing a different cell contributes zero.

One tick changes at most one of these factors. Indeed an assignment affecting two target slots, even by killing nontarget cells, would put them at distance at most two. A single artificial death affects only one slot. Thus $\prod_i f_i$ is an exact bounded martingale. Its initial value is $\prod_i Y_i(0)^{-1}=(1+O_s(\log L/L))L^{-s}$.
On success its final value is the indicator that all targets were chosen. Failure contributes at most $r^{-\omega(1)}=o(L^{-s})$ to its expectation. This gives joint probability $(1+o(1))L^{-s}$ of success with the desired choices on the fixed lists.

\begin{proof}[Conclusion of Lemma~\ref{lem:law}]
For prescribed points at $s$ distinct slots, fix one cell index in each. The probability these cells contain the prescribed points is $\prod_{i\in S}w_i(v_i)$. Given their values, Lemma~\ref{lem:prune} makes the probability of a bad list outcome at most $r^{-1+o(1)}=o(L^{-s})$. On good lists the preceding martingale argument applies uniformly. Thus the conditional chance of success with these indices is $(1+o(1))L^{-s}$, even bounding the contribution from bad lists by their probability. Sum over the $L^s$ index choices, disjoint on success since duplicates are rejected. Finally condition on success of the whole experiment, which has probability $1-o(1)$ by the case $s=0$. This proves \eqref{eq:weighted} uniformly. Taking $w=u$ gives \eqref{eq:pin}.
\end{proof}

\subsection{Exact one-slot marginals}\label{sec:exactmarginals}
\begin{proof}[Proof of the corollary]
Fix a sufficiently large instance. Write $F(w)$ for the marginals of $\mu_w$ on the original slots, after any auxiliary conditioning. For each $s$ let $\delta_s$ be the supremum of the absolute relative error in \eqref{eq:weighted} over all compatible prescriptions of size $s$ and all row distributions in the box $u/2\le w\le 3u/2$, taking zero for the empty family. For fixed $s$, $\delta_s=o(1)$.

Start at $z_0=u$ and iterate $z_{j+1}=u+z_j-F(z_j)$. Each row still sums to one. Put $\varepsilon=3\delta_1/2<1/2$. Since $|z_j-F(z_j)|\le\delta_1 z_j\le\varepsilon u$ coordinatewise, induction keeps every iterate within $\varepsilon u$ of $u$, hence in the box. Averaging the output laws gives
\[
 \nu_N=\frac1N\sum_{j=0}^{N-1}\mu_{z_j},\qquad
 \operatorname{marg}(\nu_N)=u+\frac{z_0-z_N}{N}.
\]
The relative marginal error is at most $\varepsilon/N$. Take a subsequential limit as $N\to\infty$ in the finite probability simplex on clean distinct choices. Its marginals are exactly $u$.

For each compatible prescription of size $s$, the ratio of its probability under $\mu_{z_j}$ to the uniform product is a product of $s$ factors within $\varepsilon$ of one and a factor within $\delta_s$ of one. Thus its absolute relative error is at most $(1+\delta_s)(1+\varepsilon)^s-1$. These closed linear bounds pass to every average and the same limit law. Now let the instances grow. For fixed $s$ the bound tends to zero, giving \eqref{eq:pin}. Conditional estimates follow by division.
\end{proof}

\section{Separating the two thresholds}\label{sec:join}
The complete graph threshold $g(k)$ has the right order, but $R(k)/g(k)$ cannot tend to one. In fact,
\[
 \limsup_{k\to\infty} R(k)/g(k)\ \ge\ \tfrac54(24/25)^3=3456/3125 .
\]
Since $g(k)/k^3\to0$, there are arbitrarily large $k$ minimizing $g(j)/j^3$ over $4\le j\le k$. Fix such a $k$. Set $h=\up{(k-1)/25}$, $m=k-h$, $s=g(m)-1$ and $n=\lo{cs}$ for fixed $1<c<5/4$. Join a properly colored $K_s$ with no rainbow $K_m$ to $T_h(n-s)$, giving every edge outside the $K_s$ a fresh distinct color. A rainbow $K_k$ would use at least $m$ vertices of the $K_s$, which is impossible.

The join has $b_h(n-s)$ missing edges. Since $s/k\to\infty$ and $b_a(x)=x^2/(2a)-x/2+O(a)$ by balancing, $b_h(n-s)/b_{k-1}(n)\to25(1-1/c)^2<1$. Thus the join has more than $t_{k-1}(n)$ edges, so $R(k)>n$. By the choice of $k$, $g(m)/g(k)\ge(m/k)^3$. Hence $R(k)/g(k)\ge c(24/25)^3-o(1)$ along this sequence. Let $c\uparrow5/4$. Does $R(k)/g(k)$ converge?

\section*{AI assistance and review}
OpenAI Codex was used extensively in developing the constructions and proofs, writing the manuscript and checking the arguments. An AI reviewer proposed the join in Section~\ref{sec:join}. Two AI agents checked the concentration and marginal arguments in Section~\ref{sec:samplingproof}. The proofs use no computer search. This preprint has not been peer reviewed.

\end{document}